\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{url}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\papertitle}{A coefficient of 4.45 for the Erd\H{o}s--Sur\'anyi interval product problem}
\newcommand{\authorname}{Hanchu Huang}
\newcommand{\authoremail}{\detokenize{hanchuhuang0804@gmail.com}}
\newcommand{\supplementlink}{}
\title{\papertitle}
\author{\authorname\\{\normalsize\authoremail}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Given \(n\) distinct positive integers at most \(M\), every interval of
\(M\) consecutive integers contains a subset of size at most
\(\lfloor89n/20\rfloor+\pi(9n)\) whose product is divisible by the
product of the given integers. This improves Tripodo's bound
\(6n+\pi(12n)\). We prove a
weighted inequality for prime-power divisibility by assigning each source
excess to one set of exact valuations and bounding its share of a common
target capacity. Exact rational certificates and analytic estimates for
all finer scales give a largest combined share of \(0.954834314\).
For the infimum of thresholds in the weighted inequality we prove
\(2\le c_{\inf}\le4.45\). The conjectural upper bound
\(g(n)\le(2+o(1))n\) remains open.
\end{abstract}

\section{Interval covers and a weighted inequality}
Let \(A\subset\{1,\ldots,M\}\) have \(n\ge1\) elements and let \(I\) be an
interval of \(M\) consecutive integers. Write \(\tau(A,I)\) for the
smallest size of \(B\subset I\) with \(\prod_{a\in A}a\mid\prod_{x\in B}x\).
The function \(g(n)\) is the supremum of \(\tau(A,I)\) over these instances.
One may take \(M=\max A\), since every longer interval contains a subinterval
of that length. The problem originates with Erd\H{o}s and Sur\'anyi
\cite{ES}. Erd\H{o}s asked for an asymptotic upper coefficient of two
\cite{Erdos,problem}. Tripodo proved \(g(n)\le6n+\pi(12n)\) using an
inequality for shifted sums of positive parts \cite{Tripodo}, building on
interval hinge duality and prime-power rounding \cite{Bergstrom}.
The lower construction \(g(n)\ge2n-\sqrt{6n}\) for \(n\ge3\) is
reported in \cite{lower}. Our upper bound holds for all interval lengths.

\begin{theorem}\label{th:cover}
Every instance has a cover by at most
\(\lfloor89n/20\rfloor+\pi(9n)\) distinct positions. In particular,
\(g(n)\le(4.45+o(1))n\).
\end{theorem}

Take finitely supported weights \(a_{p,e}\ge0\), indexed by primes and
positive exponents, with \(\sum_e a_{p,e}\le1\) for every \(p\). Put
\[
 b_p(x)=\sum_e a_{p,e}\ind_{\{p^e\mid x\}},\qquad
 S(x)=\sum_p b_p(x),\qquad y_+=\max(y,0).
\]
\begin{theorem}\label{th:hinge}
For \(c=89/20\), every such weight system and every \(I\) satisfy
\begin{equation}\label{eq:hinge}
 \sum_{k=1}^M(S(k)-c)_+\le\sum_{x\in I}(S(x)-1)_+ .
\end{equation}
If \(c_{\inf}\) is the infimum of universally valid thresholds, then
\(2\le c_{\inf}\le89/20\).
\end{theorem}
The weighted sums are periodic modulo the least common multiple of the
active powers, so we may translate a signed interval to positive integers
when proving \eqref{eq:hinge}. Throughout put
\[
 Q=210,\qquad H=1011/1000,\qquad \eta=19/500,\qquad W=1+\eta .
\]
The argument assigns the excess at each \(k\) with \(S(k)>c\) to one
particular set of exact prime powers. At each \(x\) we share the increments
of \((S(x)-1)_+\) among these sets. The admissible total share depends on
the weight of the prime supplying the increment.

\section{Truncation and assignment}
Discard increments with \(p^e>M/Q\). If such a power divides \(k\le M\),
then \(k/p^e<210=2\cdot3\cdot5\cdot7\) has at most three distinct prime
factors. Hence the discarded increment only occurs at sources with
\(S(k)\le4\le c\). The target positive part can only decrease. Write
\(H_0=\sum a_{p,e}/p^e\) for the remaining reciprocal mass.

\begin{lemma}\label{lem:mass}
If \(H_0\ge H\), inequality \eqref{eq:hinge} holds.
\end{lemma}
\begin{proof}
Scale the remaining increments by \(H/H_0\) and denote the new weights
at \(k\) by \(V_p\), of sum \(V\le S\). Counting multiples yields
\(\sum_{k\le M}V(k)\ge M(1-1/Q)H\), since \(M/p^e\ge Q\).
Put \(\delta=5-c=11/20\). With \(e_j\) the elementary symmetric polynomial,
\[
 (V-c)_+\le\delta e_5((V_p)_p)+(1-\delta)e_6((V_p)_p).
\]
At a Boolean vertex of weight \(j\) use
\(\binom jr\ge(j-r+1)_+\), interpolate the two thresholds by convexity,
and then interpolate in each coordinate using convexity on the left and
multiaffinity on the right. Distinct prime bases give coprime moduli,
hence \(\sum_{k\le M}e_r((V_p)_p)\le MH^r/r!\). Consequently
\begin{align}
 \frac1M\sum_{k\le M}\min(S(k),c)-1
 &\ge(1-1/Q)H-\delta H^5/5!-(1-\delta)H^6/6!-1 \nonumber\\
 &=\frac{7585640103127839073}{11200000000000000000000}>0 .
 \label{eq:margin}
\end{align}
The number of multiples of a modulus in \(I\) is at least the number in
\([1,M]\). Thus \(\sum_I S\ge\sum_{k\le M} S(k)\), and
\(\sum_I(S-1)_+\ge\sum_{k\le M}S(k)-M\), which proves the lemma.
\end{proof}

Henceforth \(H_0<H\). At a source \(k\) with \(S(k)>c\), order the
full prime powers \(q_p=p^{v_p(k)}\) of its prime divisors by their
numerical values. Reserve the largest one, of weight \(v\) (possibly
zero). Sort the remaining positive weights in decreasing order, resolving
ties by increasing prime. Stop at the first prefix whose sum \(s\) exceeds
\(W\). This exists since \(c>1+W\). Its size \(h\), first value \(w\)
and last value \(\theta\) satisfy
\begin{equation}\label{eq:prefix}
 h\ge2,\quad W<s\le W+\theta,\quad
 (h-1)\theta\le W,\quad w\le s-(h-1)\theta .
\end{equation}
Use the following bound \(t(\theta)\) for the reserved weight.
\[
\begin{array}{c|cccc}
\theta &(0,3/25] &(3/25,9/50] &(9/50,71/200] &(71/200,1]\\ \hline
t(\theta)&6/25&29/50&3/4&1
\end{array}
\]
If \(v\le\max(t(\theta),w)\), assign the source to this ordinary prefix
with its exact labels \(q_p\). Otherwise take the largest full power as
an anchor, of weight \(\beta=v>w\). Reserve the second-largest full
power. Add the remaining positive weights to the anchor in decreasing
order until their total first exceeds \(W\). At least one companion is
needed and the total available exceeds \(W\). Call the resulting labeled
set \(C\). In either branch the entire source excess is assigned to
one set. With the ordinary prefix, removing any member brings its
weight to at most \(W\). With a fixed anchor, removing any companion
has the same property.

\section{Source moments and target capacities}
For a labeled set \(C\) write \(P=\prod_{p\in C}q_p,\ T=M/P,\ \nu=\lfloor T\rfloor\)
and \(\rho=\prod_{p\in C}(1-1/p)\). At a target \(x\), \(A_C\) means
\(v_p(x)=v_p(q_p)\) for all its labels. Let \(J_i\) be the product of the
\(i\) smallest primes outside \(C\), with \(J_0=1\). If an assigned
source needs at least \(m_0\) distinct active outside bases, then
\begin{equation}\label{eq:reserve}
 \nu\ge J_{m_0},\qquad \nu\ge q_* J_{m_0-1}.
\end{equation}
Indeed the reserved outside power is at least \(q_*\), the largest
ordinary label or largest anchor companion, and divides \(k/P\) alongside
at least \(m_0-1\) other bases. Each necessary outside increment
\(z=p^e\) also obeys \(z\le T/J_{m_0-1}\). The exterior reciprocal mass
after any truncations is at most
\(H_{\rm ext}=H-\sum_{p\in C}b_p(q_p)/q_p\), or any valid upper bound
for this quantity. Capping a cumulative weight means reducing its
successive nonnegative increments and cannot increase that mass.

\paragraph{Ordinary source charge.}
Enclose \(\theta\in[l,u]\) and \(s\in[s_0,s_1]\) in a cell. Within one
layer take \(L=\max(t(\theta),\min(1,s_1-(h-1)l))\). Apart from the
reserve, all outside weights are at most \(\theta\). Capping at the
actual \(\theta\) loses at most \(L-\theta\), and enlarging this cap to
\(u\) only increases the remaining sum. At a positive source the capped
exterior sum must exceed \(c-L+\theta-s\ge c-L-W\). Using the actual cap
first gives at least \(m_0=\lfloor(c-L-W)/u\rfloor+1\) active exterior
bases. We may now discard increments larger than \(T/J_{m_0-1}\).
Writing \(U\) for the resulting exterior sum capped at \(u\), the source
charge is at most \(u(U(k/P)/u-a)_+\), where
\begin{equation}\label{eq:ordinarya}
 a=(c-L+l-s_1)/u,\qquad m=\lfloor a\rfloor+1 .
\end{equation}
In particular a charged source has at least \(m\) active outside bases.

\begin{lemma}\label{lem:moment}
Let \(M_C\) denote the assigned source excess and
\(\sigma_C=M_C/(\nu\rho)\) for a nonempty assignment. With a cap \(u\),
threshold \(a\), and \(2\le r\le m=\lfloor a\rfloor+1\), write
\(v_r=\lfloor ra/(r-1)\rfloor\). Then
\begin{equation}\label{eq:moment}
 \sigma_C\le u(v_r-a)(H_{\rm ext}/u)^r
          \frac{(v_r-r)!}{v_r!}\,D_{\rm sieve}.
\end{equation}
One can take
\(D_{\rm sieve}=\min(1/\rho,\,1+2^{h-1}/(\rho J_{m-r}))\), where
\(h=|C|\).
\end{lemma}
\begin{proof}
At Boolean vectors the largest ratio of \((j-a)_+\) to \(\binom jr\)
is reached at \(v_r\), as comparison of consecutive terms shows
(with a possible tie). Multiaffine interpolation of the symmetric
polynomial bounds the convex positive part throughout the cube.
Expand each product into increments on distinct bases. On sources paying
this charge its modulus \(z\) leaves at least \(m-r\) further bases, so
\(z\le\nu/J_{m-r}\). Among multiples of \(z\) up to \(\nu\) the
quotient must be coprime to \(P\). Inclusion--exclusion gives an upper
count \(\nu\rho/z+2^{h-1}\) by the one-sided floor errors in the prefix.
The direct count is \(\nu/z\). Summing the reciprocal products gives at
most \((H_{\rm ext}/u)^r/r!\), proving \eqref{eq:moment}.
\end{proof}

For lower bounds \(B_j\le\rho J_j\) a universal choice is
\[
 D_{h,j}=\prod_{i=1}^jp_i\prod_{i=j+1}^{j+h}(1-1/p_i),
\]
where \(p_i\) is the \(i\)-th prime. Exchanging a smaller internal prime
and a larger external prime decreases the product when the smaller is
placed outside, since \(p^2/(p-1)\) increases for \(p\ge2\).
Each factor increases with its prime. For \(h\le3\) enumerate the
distinct-base tuples of powers from \(\{2,3,4,5,7\}\) exactly, using
their \(\rho,J_j\) and \(H-l\sum 1/q_p\). All remaining cases with
\(h\le3\) have \(q_*\ge8\). For \(h\le6,\ l\ge1/8\) further split the
remaining cases by intersection with \(\{2,3,5,7\}\). Complete the
known bases with the smallest possible large primes to get sorted lower
bounds \(d_1,\ldots,d_h\) and \(\rho_{\min}\). Improve \(B_j\) by taking
the larger of \(D_{h,j}\) and \(\rho_{\min}\) times the product of the
\(j\) smallest primes excluding the known internal ones. Sifting by
only the first \(i\) internal bases gives the upper factor
\[
 \prod_{b=i+1}^h(1-1/d_b)^{-1}
 +\frac{\ind_{\{i>0\}}2^{i-1}}{B_{m-r}}\quad(0\le i\le h).
\]
Take the smallest available upper factor. Outside these refinements use
\(H\), the generic \(D_{h,j}\) and the direct or full sieve.

\paragraph{Target charge.}
At \(x\) order its positive prime components by increasing full power.
Let \(\Delta_p(x)\) be the increase of the prefix positive part over
threshold one upon inserting \(p\). These capacities sum to \((S(x)-1)_+\).
An ordinary \(C\) charges its largest label \(p\). For fixed \(x,p\),
give all earlier positive bases independent exponential clocks of rates
\(b_j(x)\), in one common ordering. On \(A_C\) ask that the first \(h-1\)
clocks be the members of \(C\setminus\{p\}\). Events for different \(C\)
are disjoint. Simultaneous successful prefixes would be nested. Strict
containment contradicts minimality above \(W\), and equal prime sets
at \(x\) have identical labels.

Let \(Y\) be the sum of the weights of earlier outside bases. At a stage
with \(i\) members remaining the chance of choosing a member is at least
\(il/(il+Y)\). Thus the event probability and target increment satisfy
\[
 \Prob(E_C)\ge\phi_l(Y)=\prod_{i=1}^{h-1}(1+Y/(il))^{-1},
 \qquad \Delta_p(x)\ge\min(l,s_0-1+Y).
\]
On \(I\), inclusion--exclusion gives \(|A_C|\ge T\rho-2^h\) and at
most \(T\rho/z+2^h\) joint occurrences of any exterior increment \(z\).
Only \(z\le q_*\le T/J_{m_0-1}\) can enter \(Y\). Consequently
\begin{equation}\label{eq:target}
 \frac{|A_C|}{T\rho}\ge y
 =1-\frac{2^h}{\max(B_{m_0},q_*^{\rm low} B_{m_0-1})},\qquad
 \E(Y\mid A_C)\le\mu=\frac{H_{\rm ext}(1+2^h/B_{m_0-1})}{y}.
\end{equation}
Here \(q_*^{\rm low}\) is the exact maximum, \(8\) or \(1\) according
to the case. Every finite row checks \(y>0\). Since \(\phi_l\) is
decreasing and log-convex, the expected payment summed over \(I\), in
units of \(T\rho\), is at least \(y\min(l,g)\phi_l(\mu)\), \(g=s_0-1\).

If \(g<l\), put \(X_j=2^j\mu\), \(1\le j\le4\). The rows check
\(X_j\ge l-g\). For \(Y\le X_j\) the payment is at least
\(d_j=\min(g,l\phi_l(X_j))\). On \([0,l-g]\) the derivative of
\((g+Y)\phi_l(Y)\) has the sign of \(1-\sum_i(g+Y)/(il+Y)\), which
is decreasing. Beyond saturation the minimum is at the right endpoint.
Markov's inequality thus gives the second lower bound
\[
 y\sum_{j=1}^4(d_j-d_{j+1})(1-2^{-j}),\qquad d_5=0 .
\]
Divide \eqref{eq:moment} by the better of the two payment bounds.
Since \(T\ge\nu\), this price times the actual expected target payment
covers \(M_C\). At a given \(x,p\) take a maximum over compatible ordinary
prices, using the disjoint events.

\paragraph{Finite ordinary mesh.}
Use consecutive endpoints from \(\{2^{-i}:0\le i\le6\}\) together with
\(3/25,9/50,71/200\). Split every interval into \(40\) equal parts.
For each \([l,u]\) and each \(2\le h\le1+\lfloor W/l\rfloor\), intersect
\(s\) with \([\max(W,hl),\min(W+u,h-1+u)]\) and split nonempty intervals
into \(10\) equal parts (one for a singleton). For every label case the
certificate supplies \(r\) and the ceiling of the price in units
of \(10^{-8}\). The payment-weight bucket \((b_0,b_1]\) is compatible
if \(l\le b_1\) and \(\min(1,s_1-(h-1)l)>b_0\). The verifier rebuilds
the entire mesh in order. It checks \(360\) terminal-weight subintervals,
\(173370\) rows, and a maximum of \(82453010/10^8\).

\section{The entire ordinary tail}
Suppose \(0<\theta<1/64\). Split the largest ordinary weight \(w\) into
\(17\) slabs \([a_0,a_1]\), using endpoints zero and
\(6/25+(1-6/25)i/16,\ 0\le i\le16\). Set
\[
 D=c-W-\max(6/25,a_1),\quad
 K_0=W-\max(0,a_0-1/64),\quad \epsilon=10^{-4},\quad
 H'=H(1+\epsilon)/(1-\epsilon).
\]
Use the actual cap \(\theta\). The exterior sum must exceed \(D\).
Here \(m_0-1=\lfloor D/\theta\rfloor\ge h+8\), using
\(h\le1+W/\theta\) and \(c-3-2\eta\ge10/64\).
Since \(p_i\ge i+1\), \(\rho^{-1}\le h+1\) and \(J_j\ge(j+1)!\).
The two relative counting errors in \eqref{eq:target} are bounded
by \((h+1)2^h/(h+9)!\le12/11!<\epsilon\).
We can use \(1-\epsilon\) for the event density and \(H'\) for the
conditional mean.

For \(z\ge2\), \(y_+\le z^y\) for real \(y\), and
\(z^b\le1+(z-1)b\) on \(0\le b\le1\). Drop the source coprimality
condition, expand over distinct outside bases, and count multiples by
\(\nu/q\) for each product modulus \(q\). The sum of normalized
reciprocal weights is at most \(H/\theta\), whence
\begin{equation}\label{eq:chernoff}
 \sigma_C\le\frac{\theta}{\rho}
 \left[\exp((z-1)H)z^{-D}\right]^{1/\theta}.
\end{equation}
In the inverse Jensen payment, with \(j=h-1\) and
\(v=\lceil H'/\theta\rceil\), the product is at most \(\binom{j+v}{j}\).
Since the first member has weight \(w\), \(j\theta\le K_0\). Also
\(v\ge j/2\). For any \(0<\alpha<1\),
\[
 {j+v\choose j}\alpha^j(1-\alpha)^v\le(1+j)^{-1/2}.
\]
Indeed the maximum in \(\alpha\) is at \(j/(j+v)\). With
\(q=\min(j,v)\) fixed, increasing the other count \(b\ge q\) multiplies
this maximum by \((1+1/b)^b/(1+1/(b+q))^{b+q}\le1\).
The central value \(\binom{2q}{q}/4^q\le1/\sqrt{2q+1}\) follows by
squaring and induction, and \(2q+1\ge h\). Similarly \(p_i\ge2i-1\)
for \(i\ge2\) gives
\[
 \rho^{-1}\le2(2h-1){2h-2\choose h-1}/4^{h-1}<3\sqrt h .
\]
Here the payment gap is at least \(\theta\), since \(\eta>1/64\).
Combining these estimates bounds the price on the entire slab by
\begin{equation}\label{eq:tail}
 \frac{3R^{64}}{(1-\epsilon)(1-\alpha)},\qquad
 R\ge \frac{\exp((z-1)H)z^{-D}}{\alpha^{K_0}(1-\alpha)^{H'}},
 \qquad R<1 .
\end{equation}
The certificate rounds \(D\) down and the two unit-base exponents up
to multiples of \(1/1024\). For \(x=(z-1)H<25\), the Taylor sum through
degree \(24\) plus \(x^{25}/(25!(1-x/26))\) bounds \(e^x\).
Clearing the exponent denominators reduces \eqref{eq:tail} to an
integer-power comparison. All \(17\) rows pass, with maximum price
\(343501911/10^9\). The ordinary ordering is shared with the finite
mesh, so these two prices are combined by a maximum.

\section{The anchor and its companions}
For a target payment weight in a bucket \((t,v]\) above \(6/25\), let
\(\tau\) be the largest layer endpoint \(3/25,9/50,71/200\) for which
the corresponding reserve bound \(6/25,29/50,3/4\) is at most \(t\).
An anchor of weight \(\beta\) can have been triggered only at an original
ordinary terminal weight at most \(\tau\). Its second reserved power has
weight at most \(w<\beta\le v\). Let \(\theta'\) be the last companion
weight, \(d=\min(\theta',\tau)\), \(k\ge1\) the number of companions,
and \(s\) the anchored total. Write
\[
 g=s-1,\qquad D=c-v-W,\qquad E=W-t .
\]
If \(\theta'\le\tau\), the overshoot \(f=(s-W)/d\) lies in \((0,1]\).
In a subcell \(j/8\le f\le(j+1)/8\), capping the reserve loses at most
\(v-d\), all unselected nonreserved values are at most \(d\), and hence
\[
 a_{\rm actual}\ge D/d+1-(j+1)/8,\quad
 g\ge\eta+dj/8,\quad k\le E/d+(j+1)/8 .
\]
If \(\theta'>\tau\), all companions exceed \(\tau\). The original
ordinary prefix before its last member contained all nonanchor weights
exceeding \(\tau\), of total at most \(W\). Every remaining weight
at most \(\tau\) is outside the new set. Thus \(S\le v+W+U_d\),
where \(U_d\) is the exterior sum capped at \(d=\tau\). The transition
cell has \(a_{\rm actual}\ge D/\tau,\ k\le1+\lfloor E/\tau\rfloor\)
and \(g\ge\eta\). It is unnecessary if \(v\le\tau\).
In both cases \(m_0=\lfloor D/d\rfloor+1\) outside bases are needed.
Every companion label and necessary outside increment is at most
\(T/J_{m_0-1}\) by \eqref{eq:reserve}.

Set \(o=\lfloor(D-E)/\tau\rfloor-2\). Since \(h=k+1\le2+E/d\),
we have \(m_0-1\ge h+o\). The elementary factorial and Euler bounds
above give both relative target errors at most
\(\epsilon_b=\max(10^{-4},12/(o+3)!)\). Indeed
\(2^h(h+1)/(h+o+1)!\) decreases from its value at \(h=2\) for
\(o\ge4\), checked in every bucket. The target density is at least
\(1-\epsilon_b\). The mean of eligible exterior weight is at most
\(\mu=H(1+\epsilon_b)/(1-\epsilon_b)\). The payment at the anchor
is at least \(\min(t,g+Y)\) if \(Y\) is the total (or capped total)
of eligible earlier outside components.

\subsection{Shared sampling within a band}
Partition \(d\) into bands \([b,b/r_0]\) with \(r_0=9/10\), starting
at upper endpoint \(\tau\). In one band and at one target anchor, select
each earlier base independently with probability
\(\alpha\min(b_j(x)/b,1)\), with the same sample for all assignments in
that band. Require that among earlier bases of full power at most
\(T/J_{m_0-1}\) the selected ones be exactly the companions. These
events are disjoint. Their eligible sets are nested as the cutoff grows,
so simultaneous events would have nested companion sets, contrary to
minimality unless they were equal, with equal exact labels.
For \(Y\) the eligible exterior sum capped per base at \(d\), the event
has probability at least
\(\alpha^k(1-\alpha)^{Y/b}\). All companions exceed or equal \(b\).
For each other base use \(\log(1-\alpha y)\ge y\log(1-\alpha)\) for
\(0\le y\le1\), and \(\min(b_j/b,1)\le\min(b_j,d)/b\).

Split the band into \(32\) equal intervals \([l,u]\). With
\(a=D/u+1-(j+1)/8\) (or \(a=D/u\) in the transition), put
\(m=\lfloor a\rfloor+1,\ r=\lfloor(D-H)/u\rfloor+2,
v_r=\lfloor ra/(r-1)\rfloor\). The rows check \(2\le r\le m,\ v_r>a\).
Lemma~\ref{lem:moment} gives
\begin{equation}\label{eq:ancmom}
 \sigma_C\le l(H/l)^r(v_r-a)\frac{(v_r-r)!}{v_r!}
       \left(1+\frac{(k+2)2^k}{(m-r+1)!}\right).
\end{equation}
Here \(d^{1-r}\le l^{1-r}\), \(\rho^{-1}\le k+2\), and the remaining
\(m-r\) exterior bases give \(J_{m-r}\ge(m-r+1)!\).
A lower bound \(g_k\) for the gap is
\(\max(\eta+lj/8,t+kl-1)\). Omit \(lj/8\) in the transition cell.

The inverse unit payment, apart from the factors
\(\alpha^{-k}/(1-\epsilon_b)\), is at most
\((1-\alpha)^{-\mu/b}/\min(t,g_k)\) by Jensen. To tighten it let
\(K=\mu+nb,\ n\in\{2,3,4,6,8,10,12\}\). For a nonnegative random
variable of mean at most \(\mu\),
\(\E(1-Y/K)_+\ge1-\mu/K\). It therefore suffices to bound
\[
 \frac{\sup_{0\le y<K}(1-y/K)(1-\alpha)^{-y/b}/
                         \min(t,g_k+y)}{1-\mu/K}.
\]
Below saturation, log-convexity bounds the ratio by the larger of
\(1/g_k\) and \((1-\alpha)^{-t/b}/t\). Above saturation, subdivide in
steps of \(b/8\), using the left endpoint in \(1-y/K\) and the right
in the exponential. Linear interpolation between adjacent integer powers
bounds the exponential above. The verifier takes the best of these prices
and the Jensen price. The allowed maximum \(k\) is
\(\lfloor E/l+(j+1)/8\rfloor\) or \(1+\lfloor E/l\rfloor\).
For \(k\) below that maximum, \(t+kl-1\le\eta\).
Thus among counts assigned to this sampling scheme the maximum and its
predecessor suffice, since the remaining factors increase with \(k\).

\subsection{One shared ordering for a fixed companion count}
Each bucket certificate assigns the first few positive companion counts
to separate orderings over all its finite bands. For a chosen \(k\), put
\[
 d_*=\begin{cases}\tau,&k\le5,\\
 \min(\tau,E/(k-1)),&k>5,\end{cases}
 \qquad R_k=(\lfloor D/d_*\rfloor+1)! .
\]
Here \(d\le d_*\) since \((k-1)d\le E\), so \(R_k\le J_{m_0-1}\).
Use the common reserve product \(R_k\) to define the cutoff
\(W_C=\lfloor M/(P R_k)\rfloor\). Every companion is eligible.
At a fixed target and anchor use one ordering of independent exponential
clocks with actual weights as rates, restricted to earlier full powers
at most \(W_C\). The first \(k\) must be exactly the companions.
As the cutoff increases, every replacement among the \(k\) smallest
clocks exchanges an old full power for a larger newly eligible one.
Hence their product strictly increases when the winning set changes.
But \(W_C\) is nonincreasing in the product of the companion labels.
Two different successful sets are impossible, including for equal cutoffs.

The target errors are now bounded by
\(\epsilon_k=2^{k+1}(k+2)/R_k<1\). For the uncapped eligible exterior
weight \(Y\), use \(\mu_k=H(1+\epsilon_k)/(1-\epsilon_k)\).
The event probability is at least \(1/P_k(Y)\), where
\(P_k(y)=\prod_{i=1}^k(1+y/(il))\).
Apart from \(1/(1-\epsilon_k)\), the Jensen inverse payment is
\(P_k(\mu_k)/\min(t,g_k)\). Also use \(K/\mu_k\in
\{5/4,3/2,2,5/2,3,4\}\). Before saturation the ratio
\(P_k(y)/(g_k+y)\) is bounded by its endpoint values, because
\((g_k+y)P_k'(y)-P_k(y)\) is increasing. After saturation write
\(P_k(y)=\sum_i d_i y^i\). A bound for the numerator in the
positive-part estimate is
\[
 \sup_{0\le y<K}(1-y/K)P_k(y)
 \le\sum_{i=0}^k d_i K^i\,\frac{i^i}{(i+1)^{i+1}},
\]
with the zero-index factor one. For \(k=1,\ K>l\) the exact maximum is
\((K+l)^2/(4Kl)\). Divide the after-saturation bound by \(t\),
combine with \(1/g_k,P_k(t)/t\) when \(g_k<t\), and divide by
\(1-\mu_k/K\). Use the best valid price with \eqref{eq:ancmom}.
For each fixed \(k\) take the maximum over finite cells, then sum over
these \(k\). For the remaining counts take a maximum in each shared
sampling band and sum over bands.

\subsection{All smaller anchor scales}
Use shared sampling in the tail. Apply \eqref{eq:chernoff} with \(z=3\),
cap \(d\) and threshold \(D\). Since \(k\le1+E/d\), the prefactor
\(d/\rho\le E+3d\le1\) from the verified tail edge down. The anchor
has gap at least \(\eta\). Since \(d/b\le1/r_0\), the price per band is
at most
\[
 \frac{\mathcal R^{1/d}}{\eta(1-\epsilon_b)\alpha},\qquad
 \mathcal R\ge e^{2H}3^{-D}\alpha^{-E}(1-\alpha)^{-\mu/r_0}.
\]
The certificate rounds \(D\) down and \(E,\mu/r_0\) up to multiples of
\(1/200\). For \(y=2H\) the exponential is bounded by its Taylor sum
through degree \(20\) plus \(y^{21}/(21!(1-y/22))\). Raising to power
\(200\) verifies the rational bound and \(\mathcal R<1\).
With initial inverse scale rounded down to \(n_0\), successive inverse
scales increase by at least \(b_0=\lfloor n_0(r_0^{-1}-1)\rfloor>0\).
The entire tail is bounded by
\(\mathcal R^{n_0}/[\eta(1-\epsilon_b)\alpha(1-\mathcal R^{b_0})]\).
The anchor audit checks \(17\) buckets, \(563\) finite bands, \(144128\)
ordinary band cells and \(17\) transition cells, totaling \(144145\).
The largest anchor price, including its tail, is \(405948526/10^9\).

\section{Combining the payments}
The ordinary and anchor choices may both charge the same \(x,p\). For
the bucket containing its positive weight put
\[
 B_{\rm total}=\max(B_{\rm ord},343501911/10^9)+B_{\rm anc}.
\]
The first bucket cannot trigger the anchor. Table~\ref{tab:budget}
lists the exact rounded-up numerators of the bounds. The rightmost
column is in units of \(10^{-9}\).

\begin{table}[htbp]\centering
\caption{Budgets by payment weight. Each bucket excludes its left endpoint
and includes its right endpoint. A zero weight never pays.}\label{tab:budget}
\small
\begin{tabular}{@{}ccrrr@{}}
\hline
Left & Right & Ordinary (\(10^{-8}\)) & Anchor (\(10^{-9}\)) & Combined (\(10^{-9}\))\\ \hline
\(0\) & \(6/25\) & 69100880 & 0 & 691008800 \\
\(6/25\) & \(1/4\) & 64594616 & 74479070 & 720425230 \\
\(1/4\) & \(3/10\) & 61750822 & 170480359 & 787988579 \\
\(3/10\) & \(7/20\) & 51391768 & 151326427 & 665244107 \\
\(7/20\) & \(2/5\) & 82453010 & 127552765 & 952082865 \\
\(2/5\) & \(9/20\) & 68904370 & 120921087 & 809964787 \\
\(9/20\) & \(1/2\) & 77432758 & 101941398 & 876268978 \\
\(1/2\) & \(11/20\) & 77432758 & 74045465 & 848373045 \\
\(11/20\) & \(29/50\) & 77432758 & 40102429 & 814430009 \\
\(29/50\) & \(3/5\) & 57805345 & 62611841 & 640665291 \\
\(3/5\) & \(13/20\) & 57805345 & 85939161 & 663992611 \\
\(13/20\) & \(7/10\) & 56555144 & 74131665 & 639683105 \\
\(7/10\) & \(3/4\) & 56555144 & 61317342 & 626868782 \\
\(3/4\) & \(4/5\) & 54355222 & 405948526 & 949500746 \\
\(4/5\) & \(17/20\) & 69433636 & 229704807 & 924041167 \\
\(17/20\) & \(9/10\) & 69433636 & 152452872 & 846789232 \\
\(9/10\) & \(19/20\) & 70120910 & 225136918 & 926346018 \\
\(19/20\) & \(1\) & 71582440 & 239009914 & 954834314 \\
\hline
\end{tabular}
\end{table}

The maximum is attained in \((19/20,1]\). Its value and the unused
fraction of capacity are exactly
\[
 \frac{954834314}{10^9}=0.954834314<1,\qquad
 \frac{45165686}{10^9}=0.045165686 .
\]
Every source is assigned once. For each assignment its target payment
times the certified price covers the source excess. At fixed \(x,p\),
disjoint events in each shared scheme bound the sum of all such payments
by the applicable combined price times \(\Delta_p(x)\). Summing over all
\(x,p\) proves \eqref{eq:hinge} when \(H_0<H\). Lemma~\ref{lem:mass}
handles the other case.

\section{From fractional weights to distinct interval positions}
\begin{proof}[Proof of Theorem~\ref{th:cover}]
An interval containing zero is covered by choosing zero, and an entirely
negative interval may be reflected. Assume \(I\) positive. Put \(N=9n\)
and \(G=\lfloor cn\rfloor+\pi(N)\). In \([1,9n]\), the distinct nonprimes
\(\{1,9\}\cup\{2j:2\le j\le\lfloor9n/2\rfloor\}\) give
\begin{equation}\label{eq:prime}
 \pi(9n)\le\lceil9n/2\rceil-1\le(9n-1)/2,\qquad
 G\le179n/20-1/2<9n .
\end{equation}
This argument applies to every \(n\ge1\).
The full interval supplies at least \(\sum_{k\le M}v_p(k)\) units of each
prime valuation, by counting multiples of each \(p^e\). Thus all of \(I\)
suffices when \(M\le G\).

Let \(F\) be the elements of \(A\) with all prime divisors at most \(N\),
and put \(r=n-|F|\). For each \(p\le N\) let
\(d_p=\sum_{a\in F}v_p(a)\). Minimize \(\sum_{x\in I}y_x\) subject to
\(0\le y_x\le1\) and \(\sum_xv_p(x)y_x\ge d_p\). The full interval
makes this feasible. With dual variables \(z_p\ge0\), box constraints
give the dual objective
\[
 \sum_{a\in F}V(a)-\sum_{x\in I}(V(x)-1)_+,\qquad
 V(x)=\sum_{p\le N} z_pv_p(x).
\]
For \(z_p>1\) its slope in that coordinate is
\(d_p-\sum_{x\in I}v_p(x)\le0\). Lowering to one cannot decrease the
objective. Write \(V=S+E_0\) with
\(S=\sum_p\min(1,z_pv_p)\). Its successive increments on \(p^e\)
have total at most one. \(E_0\) is also a nonnegative sum of prime-power
increments, and \(E_0(x)>0\) implies \(S(x)\ge1\). Only finitely many
powers need be evaluated on the two intervals. It follows that
\[
 (V-1)_+=(S-1)_++E_0,\qquad (V-c)_+\le(S-c)_++E_0 .
\]
Counts of multiples give \(\sum_I E_0\ge\sum_{k\le M}E_0(k)\).
Thus \eqref{eq:hinge} also holds for \(V\). Since
\(\sum_{a\in F}V(a)\le c|F|+\sum_{k\le M}(V(k)-c)_+\), strong duality
gives a fractional optimum at most \(c|F|\). An optimal extreme point
has at most \(\pi(N)\) strictly fractional coordinates. Otherwise the
prime rows restricted to them have a nonzero null vector permitting a
two-sided perturbation. Rounding up costs at most
\(\lfloor c(n-r)\rfloor+\pi(N)\) positions.

For each remaining \(a\) choose a full prime power \(q_a\mid a\) of base
\(p>N\). Within each chosen base process the powers in decreasing order.
At the \(j\)-th power at least \(j\) distinct original integers were
multiples of that power, hence \(I\) contains at least \(j\) multiples.
Choose one distinct from earlier choices for that base. Reuse across
different large primes or with the smooth cover is allowed, because
those valuation demands use different prime rows. For each nonunit
cofactor \(a/q_a<M/N\), choose a previously unused multiple in \(I\).
There are at least \(N\) multiples. Before the last choice at most
\(\lfloor c(n-r)\rfloor+\pi(N)+2r-1\le G-1<N\) positions have been used,
since \(c\ge2\). The selected valuations meet all demands, using at
most \(G\) distinct positions. Finally \(\pi(9n)=o(n)\).
\end{proof}

\section{Why the hinge threshold is at least two}
\begin{proof}[Lower bound in Theorem~\ref{th:hinge}]
For arbitrarily large \(d\), choose \(d\) distinct primes in a narrow
relative interval such that \(M=p_{d-1}p_d\), in increasing order,
satisfies \(p_1p_2>M/2\) and \(p_1p_2p_3>M\). Such intervals exist by
the prime number theorem. Give each prime unit weight at exponent one.
In \([1,M]\) there is no triple hit and each of the \(\binom d2\)
pair products occurs exactly once. Center a length-\(M\) target interval
at \(u=\prod_i p_i\), using left boundary
\(L=u-\lfloor(M+1)/2\rfloor\) and \(I=\{L+1,\ldots,L+M\}\).
The only point hit by two or more primes is \(u\), since any other
common multiple differs from \(u\) by at least \(p_1p_2>M/2\).
For \(1\le c<2\) the two sides of \eqref{eq:hinge} are
\(\binom d2(2-c)\) and \(d-1\). The left side exceeds the right exactly
when \(c<2-2/d\). Letting \(d\) grow and using monotonicity in \(c\)
proves \(c_{\inf}\ge2\). The universal upper bound already proved gives
\(c_{\inf}\le89/20\). This lower-bound argument concerns the weighted
inequality. The coefficient-two product-cover conjecture remains open.
\end{proof}

\section*{Certificate and AI disclosure}
The supplement includes the Python generator, the independently
implemented verifier, the complete rational certificate and its original
verification receipt. The verifier regenerates all finite bounds from
the parameters, checks coverage of cells and analytic tails, and verifies
the individual and combined budgets. The source and target arguments
above extend these checks to every real weight and interval length.
The three finite narrow-band examples and auxiliary searches in the JSON
are additional checks. \supplementlink

OpenAI Codex contributed to the arguments, the
design and implementation of both programs, and the preparation of the
manuscript. The finite arithmetic was rechecked locally by a separately
implemented program. This submission supplies a computer-assisted proof.
The coefficient-six formalization cited in \cite{Tripodo} pertains to
Tripodo's theorem.

\end{document}